\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,hmargin=1.12in,vmargin=0.93in]{geometry}
\usepackage{amssymb,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{RGB}{19,67,103}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\hypersetup{pdftitle={Improved upper bounds for binary codes of lengths 22 and 23},pdfauthor={Roy van Rijn}}
\DeclareMathOperator{\tr}{tr}
\newcommand{\F}{\mathbb F}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\title[Binary codes of lengths 22 and 23]{Improved upper bounds for binary codes\\
of lengths 22 and 23}
\author{Roy van Rijn}
\begin{document}
\begin{abstract}
We prove $A(22,10)\le80$ and $A(23,10)\le148$ for arbitrary binary
codes by excluding codes of sizes 81 and 149, respectively. At length 22
we count triangles of codewords and use the parity of column sums to
obtain incompatible bounds on a third spectral moment. At length 23
we join words at distances divisible by four. A cubic moment limits the
number of edges, forcing a large independent set in many cases. A binary
orthogonal representation then forces more edges incident to this set
than the first two character moments allow. Signed sums on opposite
coordinate slices exclude the remaining cases. Both proofs use finite
integer checks.
\end{abstract}
\maketitle

\section{Two exclusions at distance ten}

How many binary words of a given length can we choose if each pair
must differ in at least ten positions? Write $A(n,d)$ for the largest
size of a subset of $\{0,1\}^n$ with minimum Hamming distance at least
$d$. We impose no linearity or symmetry conditions.

\begin{theorem}\label{main}
\[
      A(21,9)=A(22,10)\le80,\qquad
      A(22,9)=A(23,10)\le148 .
\]
\end{theorem}

Puncturing one position decreases distance by at most one. Conversely,
appending a parity bit to a distance-nine code gives even weights
and minimum distance at least ten. This proves both equalities.
Taking a subset before puncturing and extending, we need only
exclude even codes of sizes 81 and 149, respectively.

At length 22, Gijswijt, Mittelmann and Schrijver
\cite[Table~1]{GMS} obtained 84 by semidefinite programming on
quadruples. Luo et al.\ \cite[Appendix F.2, p.~44]{Luo} and the
Shoal team \cite{Shoal} each reported 82. At length 23 the upper
bound 150 appears in the 1976 table of Best et al.\
\cite[Table~1]{Best76} and in Brouwer's table \cite{Brouwer}.
The quadruple bound of \cite[Proposition~1 and Table~1]{GMS}
at these parameters is 151.324. Our proofs use none of these
numerical bounds. Both exact maxima remain undetermined here.

\subsection*{From pair counts to local constraints}
Represent a bit $u$ by $(-1)^u$. The inner product of two rows
$x,y$ is $n-2d(x,y)$. Summing over ordered pairs gives the sum of
the squares of the column sums. When the number of rows is odd,
each column contributes at least one. In both proofs we exploit this
parity and keep track of which pairs share a word.

At length 22 we follow the strategy of comparing spectral moments
described in \cite{Shoal}. For example, two words at distance 12
contribute more information if they are both at distance 14 from
a third word. Section~\ref{length22} counts these triangles and
several other types. The difficulty is to use the same triangle
at different centres without exceeding its contribution to the
moment. Fifteen incidence patterns suffice to check the resulting
local inequalities. The odd column sums supply the last term
in the contradiction.

At length 23 call a pair at distance 12, 16 or 20 a \emph{contact}.
The distance-16 edges alone form a triangle-free graph, since each
coordinate contributes at most two to the perimeter of a triangle.
A cubic moment limits the other contacts. We delete vertices until
the remaining distance-12 edges form a matching and all distance-20
edges are gone. When the edge count is small enough, a large
independent set follows from a degree estimate
(Lemma~\ref{ind}). This extends the degree-sum approach of
Shearer \cite{Shearer} to a graph in which triangles can occur
along the matching.

Why should an independent set be a problem? In a binary orthogonal
representation, 21 independent words leave only three dimensions
free. Every outside word touching exactly two of the 21 has the
same residual vector. Disjoint pairs of neighbours therefore force
new contacts. Section~\ref{orthogonal} uses this restriction to
bound the number of outside words with few contacts, while the
first two character moments bound the total number of contacts
to the set.

A second graph, on the 23 positions, records pair character sums
modulo eight. It controls the cost of the exceptional distances in
the cubic moment. Where the independent-set argument alone does
not suffice, we compare signed sums on the two slices of a
coordinate. Sections~\ref{profiles} and~\ref{zero} give the finite
case analysis. Appendix~\ref{hand} shows how the same cubic and
signed counts give the weaker bound 149 by hand. The proof of
Theorem~\ref{main} is independent of the appendix.

\section{Length 22. Bounding the third moment}\label{length22}

Let $H$ have the 81 sign vectors $x_i$ as rows. Put
\[
 G=HH^T,\quad D=H^TH-81I,\quad E=\tr D^2,\quad
 P=HDH^T=G^2-81G .
\]
Here $D$ has zero diagonal. Each off-diagonal entry is odd, so
$E\ge22\cdot21=462$. For $i\ne j$ put
$e_{ij}=(d(x_i,x_j)-10)/2$ and set $e_{ii}=0$. Write $B=(e_{ij})$ and
\[
 r_i=91/2-\sum_j e_{ij},\qquad
 z_i=16\sum_j e_{ij}(e_{ij}-1)-978 .
\]
With $J$ the all-ones matrix, $G=20I+2J-4B$ has row sums $4r_i$.
Squaring gives
\begin{equation}\label{P}
 P_{ii}=z_i,\quad
 P_{ij}=41(4e_{ij}-2)-404+8(r_i+r_j)+16(B^2)_{ij}\quad(i\ne j).
\end{equation}
Indeed the diagonal of $G^2$ is
$22^2+4\cdot80+16\sum_j e_{ij}(e_{ij}-1)$, and the cross terms
between $J$ and $B$ give $-8(91-r_i-r_j)$.
Since $\tr D=0$, we have $\sum z_i=\tr P=E$.

Write $U=81+\sqrt E$. All eigenvalues of $D$ have magnitude at most
$\sqrt E$, so the eigenvalues of $G$ belong to $[0,U]$.
Each column sum is odd. Taking the sum of their squares, testing
$G^2\preceq UG$ on the all-ones vector and taking a trace give
\begin{align}
 4\sum_i r_i&=\norm{H^T\one}^2\ge22,\qquad
       4\sum_i r_i^2\le U\sum_i r_i, \label{rowsum}\\
 \sum_i\norm{x_iD}^2&=81E+\tr D^3\le UE . \label{third}
\end{align}
Our lower bound for the last sum will use the common neighbours
counted with multiplicities by $B^2$.

\subsection{Agreement sets}
Fix a row as centre. Let $t,a,b$ count its neighbours at distances
$12,14,16$. Represent each neighbour by its set of agreements with
the centre. Distances are symmetric difference sizes. At most one
neighbour is at distance at least 18, since two sets of size at most
four cannot be ten apart. Denote its $e_{ij}$ by $g$ or put $g=0$
if absent. Then
\[
 r=91/2-t-2a-3b-g,\qquad z=16(2a+6b+g(g-1))-978.
\]
Call the $b$ six-sets blocks. Two blocks meet in at most one point.
Eight blocks would use 48 incidences on 22 points, giving at least
$18\binom22+4\binom32=30$ pair intersections by balancing the
point degrees, more than $\binom82$. Thus $b\le7$. If $g=4$ the
blocks avoid the four-set and $b\le4$ since five need at least
$30-\binom52=20$ points. For $g\ge5$ we have $b=0$, and $g=6$
also forces $a=0$. Consequently, except at complementary pairs,
\[
 z+16r=-250+16(3b+g(g-2)-t)\le86 .
\]
Both ends of a complementary pair have $z=-498$ and their $r$'s
cancel. Summing and using \eqref{rowsum} yields $E\le81\cdot86=6966$.

An eight-set meets a block in at most two points, another eight-set
in at most three and a four-set in at most one. A ten-set meets
a block in at most three and an eight-set in at most four.
An intersection smaller than its stated maximum will give us
information about a triangle.

\subsection{Assigning the contributions of a triangle}
Choose $u\ge0$ and $y\ge2u$. Put $w_{ij}=u,6u,y$ at distances
$12,16,18$ respectively and zero elsewhere. For each centre define
$R$ by the following table, using $[v]_+=\max(0,v)$ and zero for
unlisted cases.
\[
\begin{array}{ll@{\qquad}ll}
\toprule
\text{Condition}&R&\text{Condition}&R\\ \midrule
b=4,\ g=4 &[a-9]_+&b=7,\ a\le6 &[3t/2-15]_+\\
b=5 &[a-13]_+&b=7,\ a=7 &[3t/2-6]_+\\
b=6 &[4a-41]_+&b=7,\ a=8 &\max(2,3t/2-3/2)\\
&&b=7,\ a=9 &\max(9,3t/2+6)\\\bottomrule
\end{array}
\]

\begin{lemma}\label{charge}
One has $a\le9$ when $b=7$, and
$\displaystyle\sum_{i,j}w_{ij}(B^2)_{ij}\ge8u\sum_i R_i$.
\end{lemma}

\begin{proof}
We allocate the left side among the three vertices of each triangle.
An entry $c$ in the last column allocates $8uc$ to the vertex
with the two indicated incident sides.
\[
\begin{array}{ccr}
\toprule
\text{Incident sides}&\text{Opposite side}&c\\ \midrule
14,14&12&1\\
14,16&12\text{ or }14&3\\
14,18&12&1\\
12,16&12,14\text{ or }16&3/2\\
12,14&12&1/2\\\bottomrule
\end{array}
\]
To see that these allocations fit, put $e_p=(p-10)/2$ and let $w_p$
be the weight at distance $p$. A triangle with sides $p,q,s$ supplies
$2(w_p e_qe_s+w_q e_pe_s+w_s e_pe_q)$, including both orientations.
For sides $12,14,16$ this is $36u$, precisely $8u(3+3/2)$.
For $14,14,16$ it is $48u$, paying 3 units twice.
The remaining types receiving allocations are
$12,14,14$, $12,14,18$, $12,12,16$, $12,16,16$ and $12,12,14$.
Substitution at $y=2u$ gives at least the required $1,1,3,3,1$
units respectively. Increasing $y$ preserves these inequalities.

At the centre, let $J_8$ count pairs of eight-sets meeting in two
points. Let $L$ count incidences of an eight-set and a block meeting
in fewer than two points. The first two lines give $J_8+3L$ units.
If $g=4$, each eight-set avoiding the four-set gives another unit.
The finite incidence lemma below supplies the required estimates.

For $b=4,g=4$ or $b=5$, remove every eight-set failing a maximum
intersection with a block or the four-set, then one endpoint of
each pair counted by $J_8$ still present. Each deletion is paid for.
At most 9 or 13 sets remain by Lemma~\ref{local}(i).
For $b=6$ apply Lemma~\ref{local}(ii) directly.

For $b=7$ call a ten-set tight if it meets each block in three points.
Each other ten-set earns at least $3/2$ units from the fourth line.
A tight $T$ earns $p(T)/2$ from the last line, where $p(T)$ counts
eight-sets meeting $T$ in three points. Thus we have at least
\[
 J_8+3L+\frac32 t-\frac12\sum_{T\ {\rm tight}}(3-p(T)).
\]
There are at most ten tight sets by Lemma~\ref{local}(iii), giving
the bound when $a\le6$. For $a=7,8,9$ the sharper inequalities
there give the stated bounds, retaining also the lower bounds on
$J_8$. This proves the lemma subject to the following finite check.
\end{proof}

\subsection{The incidence calculation}
\begin{lemma}\label{local}
With the preceding notation and distance restrictions on 22 points
the following assertions hold.
\begin{enumerate}
\item[(i)] For $b=4,g=4$ or $b=5$, a family of eight-sets meeting
every block and any four-set in the maximum number of points, with
$J_8=0$, has size at most 9 or 13 respectively.
\item[(ii)] For $b=6$ we have $4a-J_8-3L\le41$.
\item[(iii)] For $b=7$ we have $a\le9$ and at most ten tight sets.
At $a=8,9$ we have $J_8\ge2,9$ respectively. For $a=7,8,9$,
respectively,
\[
 \sum_{T\ {\rm tight}}(3-p(T))\le 2J_8+6L+
 \begin{cases}12&a=7,\\3&a=8,\\-12&a=9.\end{cases}
\]
\end{enumerate}
\end{lemma}
\begin{proof}[Proof by finite enumeration]
Use $n=18$ points for the blocks in (i) when $b=4$, reserving the
four-set separately, and $n=22$ otherwise. Write $d_v$ for the
degree of a point in the blocks, $h$ for the number of disjoint
block pairs and $s$ for the number of unused points. Subtracting
$\sum_{d_v>0}(d_v-1)=6b-n+s$ from
$\sum_v\binom{d_v}2=\binom b2-h$ gives
\[
 h+s+\sum_{d_v>0}\binom{d_v-1}2=\binom b2-6b+n .
\]
The right side is $0,2,1,1$ at $b=4,5,6,7$. A point of degree
four would require three units. Thus each unit is an unused point,
a missing pair, or a triple point. Complete all remaining block
pairs with ordinary double points and fill each block to six with
private points. This determines all incidence labels up to
permutations of equal labels.

When two units are available, there are three choices including
an unused point. Two missing pairs either meet or are disjoint.
A missing pair and a triple can share one point or none in the
block index set. Two triples must share exactly one index since
there are only five indices and no pair can be repeated.
This gives eight cases. The following table records the numbers
of eligible eight-sets in the search. In the five-block row the
cases occur in the order just described, with two unused points
first, then an unused point with a missing pair or a triple.
For one unit the order is unused point, missing pair, triple.
\[
\begin{array}{cl}
\toprule
 b&\text{Numbers of vertices}\\\midrule
 4&1944\\
 5&2115,\ 2268,\ 2214,\ 2520,\ 2484,\ 2484,\ 2430,\ 2268\\
 6&2685,\ 2195,\ 2916\\
 7&465,\ 155,\ 591\\\bottomrule
\end{array}
\]

Generate the eight-subsets in increasing point order, stopping
when an intersection cap is exceeded. In (i) require the stated
equalities and join two sets exactly when their intersection has
size at most three and differs from two. In (ii) and (iii) allow
all intersections of size at most three and mark those of size two.

In (ii) consider a smallest violating family. Give an eight-set
value four minus three times the number of blocks where it misses
the maximum. Its marked degree must be strictly smaller than its
value, since otherwise deleting it would preserve the violation.
Keep only values 4 and 1 and forbid marks at value 1. The score is
the sum of the values less the number of marks. For (i) use value
1 everywhere. For either search, each addition to a family satisfying
the degree restrictions increases its score by at least one.
It suffices to detect a score above $9,13,41$, respectively.

For (iii), 21 incidences on a tight ten-set require a triple point
and nine double points. There is only one possible triple point,
and the remaining 18 double points support the nine-sets obtained
by deleting it. For $N$ tight sets the distance condition gives
$10\binom N2\le18N^2/4$, so $N\le10$. Generating all tight
ten-sets gives 228 candidates in the triple case and none otherwise.
Test every eight-set clique of size 7 through 10, rejecting size
10 or a failure of the mark bounds. In each remaining clique keep
the tight candidates meeting each eight-set in at most four points.
Test the last inequality in (iii) by a second clique search with
intersections at most five and vertex values $3-p(T)$. Discard
nonpositive values, which cannot increase the maximum. The empty
family is included.

Here are full search rules for reproducing the computation.
Permute adjacent points of equal incidence label and use any
transposition of block indices preserving the multiset of labels.
Lift such a transposition by matching equal labels in order after
relabeling. These generators preserve all restrictions, including
the tight-set test. Partition compatible unordered pairs into orbits
under these generators by identifying each pair with its images.
Order the orbits by their least pairs in lexicographic vertex order.
For each orbit start with its least pair and allow only edges in
that orbit or later ones. Indeed the earliest pair orbit in any
violating family admits this choice of representative, and moving
the family preserves all its pair orbits.

At a node, try each candidate, passing to its child only later common
neighbours. In (i) and (ii) drop extensions exceeding a marked degree
cap. Stop a branch when the current score plus the sum of remaining
values less their marks to the current family cannot exceed the
limit. Further marks only decrease that bound. In (iii) stop when
size seven is unreachable, testing the current family first. In the
tight-set search, add remaining positive values for an upper bound.
These tests exhaust the possibilities. The accompanying program
finds no violation in any of the fifteen cases.
\end{proof}

\subsection{Testing a row against its neighbours}
Write
\[
 v_i=\sum_j w_{ij}x_j,\quad Y=\sum_j w_{ij},\quad
 W=\sum_j w_{ij}^2,\quad X=\sum_{j\ne i}w_{ij}(4e_{ij}-2).
\]
Then $x_i\cdot v_i=-X$ and $\norm{v_i}^2\le20W+2Y^2$, since
$G_{jk}\le2$ off the diagonal and the weights are nonnegative.
Expanding $\norm{x_iD-v_i-\lambda x_i}^2\ge0$ gives
\[
 \norm{x_iD}^2\ge 2\sum_j w_{ij}P_{ij}-20W-2Y^2
                         +2\lambda(z+X)-22\lambda^2 .
\]
Maximize at $\lambda=(z+X)/22$ and sum over $i$. In \eqref{P}
the two imbalance terms have equal weighted sums by symmetry.
Lemma~\ref{charge} and \eqref{third} now give
\begin{equation}\label{test}
\begin{split}
 UE&\ge\sum_i L_i,\\
 L_i&=\frac{(z+X)^2}{22}-20W-2Y^2
                 +2\big((16r-404)Y+41X+128uR\big).
\end{split}
\end{equation}
It is essential to sum before applying the triangle estimate.

The last step is to bound $L_i$ below by an expression affine in
$z,r,r^2$. For constants $A,H_0,Q$ take
\[
 c=\min\{L_i-Az-H_0r+Qr^2\}
\]
over all row counts specified below. With $Q\ge0$ and $H_0\ge QU/4$,
summing this minorant, using $\sum z_i=E$ and applying \eqref{rowsum}
twice gives
\begin{equation}\label{finaltest}
 0\ge81c+(A-U)E+\tfrac{11}2(H_0-QU/4).
\end{equation}
The last term retains the odd column sums.

\begin{samepage}
Here are six rational choices giving a strictly positive right side
in \eqref{finaltest}. Divide the last five columns by $100000$.
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
$E$ & $u$ & $y$ & $A$ & $H_0$ & $Q$\\ \midrule
462--1149&105022&1371878&12235019&209492640&5875182\\
1150--1428&113856&1491371&13327690&228871919&6743804\\
1429--2257&123388&1619406&14524295&250169476&7786514\\
2258--3976&156684&2227082&18995854&326878675&9076345\\
3977--5582&369563&4538026&50063576&935632159&24034778\\
5583--6966&581395&6282979&100678580&1872841455&28758148\\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}
For each row of this table take $g\in\{0,4,5,6\}$ and all
nonnegative integers $a,b,t$ with $a+b+t+\one_{g>0}\le80$ and
$b\le7$. Impose $b\le4$ if $g=4$, $b=0$ if $g\ge5$, $a=0$
if $g=6$, and $a\le9$ if $b=7$. These are 41,006 profiles. Compute
$r,z,R$ as above and use, with $f=\one_{g=4}$,
\[
 X=2ut+60ub+14yf,\quad Y=u(t+6b)+yf,\quad W=u^2(t+36b)+y^2f .
\]
For example, the first minimum is $-916641451643/6875000000$.
For every integer $E$ in the indicated interval, substitute
\[
 81+\frac{1+\lfloor\sqrt{10^{24}E}\rfloor}{10^{12}}
\]
for $U$ in both the constraint $4H_0\ge QU$ and \eqref{finaltest}.
This is an upper bound, so it only makes the two tests harder.
In all six intervals the constraint holds and the right side is
positive. This contradicts \eqref{finaltest} and proves the length-22
assertion of Theorem~\ref{main}.

\section{Length 23. Character sums and the cost of contacts}\label{costs}

Let $C$ be an even code of length 23 and minimum distance at least ten.
Write $x_I=\prod_{i\in I}x_i$ and $S_I=\sum_{x\in C}x_I$, omitting
braces and commas in subscripts. For $X=x\cdot y$ put
$K_j=\sum_{|I|=j}x_Iy_I$. Thus $K_1=X$, $2K_2=X^2-23$ and
$6K_3=X^3-67X$. We use
\[
 P(X)=(X-3)(X+5)(X+9)=118+70K_1+22K_2+6K_3,\qquad
 8W(X)=4+K_1+K_2.
\]
The cubic vanishes at three distances, and the quadratic distinguishes
distance 16 from the other two.
\[
\begin{array}{c|rrrrrrrr}
 d&0&10&12&14&16&18&20&22\\ \hline
 -P/128&-140&0&1&0&0&4&15&36\\
 W&35&0&-1&0&3&8&15&24
\end{array}
\]
Let $e$ be the sum of $-P/128$ over unordered pairs of distinct
words. Since $\sum_{x,y\in C}x_Iy_I=S_I^2$, summing the cubic
over ordered pairs, including the diagonal, gives
\begin{equation}\label{cubic}
 70\sum_i S_i^2+22\sum_{i<j} S_{ij}^2+6\sum_{i<j<k} S_{ijk}^2
       +256e=|C|(17920-118|C|).
\end{equation}

The signs of the sums are constrained by integer cell counts.
A pattern $\epsilon$ on $J$ occurs $n_\epsilon$ times, where
expanding its indicator gives
\begin{equation}\label{cells}
 2^{|J|}n_\epsilon=\sum_{I\subseteq J}\epsilon_I S_I .
\end{equation}
Best et al.\ \cite[Theorem~8]{Best} use column congruences for
extremal size $|C|\equiv2\bmod4$. Chen, Zhu and Long
\cite[Theorem~2]{CZL} bound sums of squares by counting cosets.
See also the projection and capacity bounds of Tseng and Yu
\cite[Lemma~6 and Theorems 7 and 13]{TY}. We derive the residues
we need directly from individual cells at fixed size.

\subsection{The column graph at size 149}
From now until the end of Section~\ref{zero}, take $|C|=149$.
Switch all columns of odd weight, negating their signs. Their number
is even by row parity, and switching changes column parity since
the code size is odd. Hence all rows and columns now have even weight.
Every $S_I$ is one modulo four by column parity. At levels one to
three write
\[
 S_i=1-4p_i+8u_i,\quad S_{ij}=1-4q_{ij}+8v_{ij},\quad
 S_{ijk}=1-4h_{ijk}+8g_{ijk}
\]
with binary marks $p,q,h_{ijk}$. Let $A$ be the $m$ positions with
$p_i=0$, and $B$ the $w=23-m$ others. Write $a,b,c$ for the numbers
of edges of $q$ in $A$, in $B$ and across. Write $h=\sum h_{ijk}$.
All sums of displacements count unordered index sets once. Put
$U=\sum|u_i|$, $V=\sum|v_{ij}|$ and let $V_i,G_i$ count the absolute
pair and triple displacements incident to $i$.

The all-plus triple in \eqref{cells} gives
\begin{equation}\label{marks}
 h_{ijk}\equiv |\{i,j,k\}\cap A|+q_{ij}+q_{ik}+q_{jk}\pmod2 .
\end{equation}
Summing the two-minus cell $(149-S_i-S_j+S_{ij})/4$ over $j\ne i$
gives an even total by row and column parity. Hence
$d_i=\deg_q(i)\equiv w+p_i\bmod2$, and $c$ is even.
Also $a+b\equiv w\bmod2$ by summing $K_1+K_2$ against the all-plus
vector, since $4+K_1+K_2$ is divisible by eight at every even distance.

Let $D_1,D_2,D_3$ be the costs of the displacements. At a mark
$\eta$ a displacement $z$ costs $16\lambda((1-4\eta)z+4z^2)$
with $\lambda=70,22,6$, respectively. Subtracting the squares
of the least representatives in \eqref{cubic} gives
\begin{equation}\label{budget}
 D_1+D_2+D_3+256e=32560-560w-176(a+b+c)-48h .
\end{equation}
In particular the costs per unit are at least $1120,352,96$,
respectively, and at unmarked pairs and triples at least $1056,288$.
For $Z(Y)=(\sum_{x\in Y}x_I)_{1\le |I|\le2}$ put $F=\norm{Z(C)}^2$.
Then
\begin{equation}\label{energy}
 F=276+8(w+a+b+c)+D_1/70+D_2/22 .
\end{equation}

We will also need
\begin{equation}\label{incidence-parity}
 G_i\equiv 1+u_i+V+V_i\pmod2,\qquad D_1+D_2+D_3\ge544 .
\end{equation}
Indeed, summing $8W$ at the all-plus centre with multiplier $y_i-1$
gives
\[
 3(S_i-149)+\sum_{j\ne i}S_{ij}+
 \sum_{j<k,\ j,k\ne i}S_{ijk}-\sum_{j<k}S_{jk}\equiv0\pmod{16}.
\]
At zero displacements the left side is eight modulo 16. To see this,
put $l=a+b+c$. On deleting $i$, switch $q$ across the set of $j$
with $\one_{j\in A}+q_{ij}$ odd. Equivalently, take the
$j$ with $p_j=q_{ij}$. Their number is even since
$w-p_i+d_i$ is even. Each has degree $d_j-q_{ij}\equiv w\bmod2$
after deletion. Thus the cut contains an even number of edges.
The number of possible pairs across it is a multiple of four,
so switching leaves the edge count equal to $l-d_i$ modulo four. By
\eqref{marks} the number of marks through $i$ is this count on $B$
and its complement in $\binom{22}2$ on $A$. Substitution gives the
stated residue and hence the parity in \eqref{incidence-parity}. For the cost
bound only $U=0,V\le1$ need checking. Without a pair displacement
at least eight triple units are needed. With one pair, precisely its
two endpoints require odd incidence, which one triple cannot supply.

\section{Forcing an independent set}\label{force}

In a graph with a specified matching call the other edges plain.
Write $\alpha$ for the maximum size of an independent set.
The following bound allows triangles along the matching.
\begin{lemma}\label{ind}
Suppose the plain graph is triangle-free, each matching edge is in
at most four triangles, and the total maximum degree is at most 44.
With $N$ vertices, $E$ edges in all and $H$ matching edges,
\[
 10^7\alpha\ \ge\ 2224260N-103936E-451680H .
\]
\end{lemma}
\begin{proof}
A type $(d,m')$ records the total degree and the indicator of being
matched. In this proof only, write $m'$ as $i$. Use five numbers
$f,b,p,q,r$ for each type. The accompanying table gives their
numerators with denominator $10^{11}$, indexed by $-d$ for $(d,0)$
and by $d$ for $(d,1)$. Here are all the tests on the table.
We suppress the type subscript at a vertex and use primes at its
neighbour of type $(d',i')$.
\[
 10^7 f\ge2224260-51968d-225840i,\qquad b\ge0,\quad r\le0 .
\]
Losing $j$ plain neighbours increases $f$ by at least $jb$ for
$0\le j\le d-i$. The same holds starting at $(d-1,0)$ with the
original $b$ if $i=1$, and the gain $a=f_{d-1,0}-f$ on losing
the mate alone is nonnegative.

For a plain edge let $x,y$ indicate the triangles completed by the
respective mates of its ends. For every $x\le i,y\le i'$ in
$\{0,1\}$ with $x+y<\min(d,d')$ check
\begin{equation}\label{credit}
 p+xq+yr+p'+yq'+xr'\le(d'-1-x-y)b+(d-1-x-y)b'.
\end{equation}
Test this when $d>i,d'>i'$. For unmatched vertices require
$(d+1)f-dp-2\lfloor d/2\rfloor r\le1$. For a matched pair put
\[
 L(d,d',t)=(d+1)f-(d-1)p-tq-2\lfloor(d-1)/2\rfloor r-(d'-1-t)a .
\]
Require $L(d,d',t)+L(d',d,t)\le2$ for all integers from zero to
$\min(4,d-1,d'-1)$. These finite tests are performed by
\texttt{potential}. Linear programming to find the table need
not be reproduced.

We prove $\alpha\ge\sum f$ by induction from the empty graph.
Sum the loss in this potential on deleting a closed neighbourhood
over all choices of centre. Each vertex disappears $d+1$ times.
On a plain edge the first vertex survives and loses its neighbour
$d'-1-x-y$ times, since every common neighbour must be a mate.
Thus \eqref{credit} assigns valid lower bounds for the combined gain
on both orientations. At a vertex the sum of the $y$ indicators is
twice the number of matching edges among its plain neighbours,
at most $2\lfloor(d-i)/2\rfloor$. This term matters even at an
unmatched vertex. At a matched vertex the sum of the $x$ indicators
is the number $t$ of triangles through its matching edge. It loses
its mate while surviving $d'-1-t$ times. Consequently the loss
summed over the choices of centre is at most $N$ by the last two
tests. Some deletion costs at most one, and its centre can be
added to the independent set given by induction. Summing the
linear lower bound for $f$ proves the lemma.
\end{proof}

\subsection{Deleting the expensive contacts}
For any two distinct words there are at most six common distance-16 neighbours,
and at most four if the words are at distance 12. Indeed their
distance $l$ is at most 14 if such a neighbour exists. The neighbour
differs in $l/2$ of the $l$ varying places, and agrees with the pair
in $7-l/2$ of the fixed places. Thus the projections of the neighbours
on the varying places have minimum distance at least $l-4$.
For $l=10,12,14$ the bounds are $6,4,3$ by
$(l-4)\binom{M}2\le lM^2/4$ on $M$ projections, counting differences
coordinate by coordinate.

First delete an endpoint of a distance-20 pair while possible,
then a vertex on two or more distance-12 pairs while possible.
Write $R$ for the deleted set, $r=|R|$ and $H_0=e-2r\ge0$.
The remaining contact graph has $N=149-r$ vertices with at most
$H_0$ matching edges at distance 12. Its plain edges have distance 16.
It satisfies the triangle conditions of Lemma~\ref{ind}.
If a degree exceeds 44 then at least 44 plain neighbours contain
only matching edges, giving an independent set of size 22 directly.

We give precise upper bounds for the remaining edge count $E$.
Writing $z_x=Z(\{x\})$, expansion gives
\begin{align}
 \norm{Z(Y)}^2&=280|Y|-4|Y|^2+16\sum_{\{x,y\}\subset Y} W(x\cdot y),
 \label{norm}\\
 8\sum_{y\in C,\ y\ne x}W(x\cdot y)&=316+z_x\cdot Z(C).
 \label{row}
\end{align}
The full sum of $W$ on unordered distinct pairs is
$(47084+F)/16$. It pays at least three per contact less four
per unit of exceptional weight. Thus
\begin{equation}\label{edge1}
 E\le(47084+F+64e)/48-2r .
\end{equation}
Indeed, for each deletion charged to a distance-20 edge, the
surplus on this edge alone pays for the second lost contact.

Put $J=\min(\lfloor r^2/4\rfloor,\lfloor(20r+3r^2)/24\rfloor)$.
There are at most $J$ distance-16 edges inside $R$. For the first
bound sum the degrees at the ends of each such edge, at most $r$,
and apply Cauchy--Schwarz. The second follows from
$0\le\norm{\sum_{x\in R}x}^2$, using inner products at most three,
or minus nine at distance 16. For any lower bound
$L\le316+z_x\cdot Z(C)$ valid for every word we have
\begin{equation}\label{edge2}
 48(E-J)\le47084+F+64H_0-2rL .
\end{equation}
In fact subtract \eqref{row} summed on $R$ from the full pair sum
in units of $16W$, restoring the internal pairs once. In those
units the internal distance-16 edges cost at most $48J$. Positive
internal contributions at distances $18,20,22$ are at most
$64$ times the remaining weight on the pair, even allowing two
units already charged for deleting a distance-20 endpoint.
Each surviving distance-12 pair needs 64 units to count as an edge.
This proves \eqref{edge2}. We may also replace $rL$ by
\[
 316r-\sqrt{F(280r+8r^2+32e)}
\]
by \eqref{norm}, since internal distances $18,20,22$ contribute
at most $32e$ there. For a pointwise estimate, writing $s=\sum x_i$,
\[
 -3s+(s^2-23)/2=(s-3)^2/2-16
\]
gives $L=300-4(m+a+b+c)-8(U+V)$ by bounding every correction in
absolute value. All these estimates permit replacing $F$ by an
upper bound.

\section{The cost of a large independent set}\label{orthogonal}

Let $S$ be an independent set of $t=21$ or 22 words in the full
contact graph. For $x\notin S$ write $T_x\subseteq S$ for its neighbours
there, and $D(S)=\sum_{x\notin S}|T_x|$. Then
\begin{equation}\label{upper}
 24D(S)\le316t+\sqrt{(280t-4t^2)F}+32e .
\end{equation}
Indeed sum \eqref{row} over $S$. Each crossing contact contributes
at least 24, allowing a deficit of 32 for each pair at distance 12.
The other crossing pairs contribute nonnegatively. Internal pairs contribute
$X_0=16\sum_{\{x,y\}\subset S}W(x\cdot y)\ge0$. By \eqref{norm}
the square root initially has the additional $X_0$ inside the
factor multiplying $F$, but we also subtract $X_0$ outside.
The resulting expression decreases in $X_0$, since
$F\le276+32560/22<1800$ by \eqref{budget} and \eqref{energy}.

\subsection{An orthogonal representation}
On the even subspace of $\F_2^{23}$ with two further binary entries
use the quadratic function to $\mathbb Z/4\mathbb Z$
\[
 Q(v,a',b')=\wt(v)+a'+2a'b' .
\]
Its polar difference divided by two is the nonsingular bilinear form
$v\cdot w+a'c'+a'd'+b'c'$ against $(w,c',d')$. Lift a word $v$
to $(v,1,\wt(v)/2\bmod2)$. These vectors have $Q=1$ and their
off-diagonal products are exactly the contact indicators, by the
formula for the weight of a binary sum. Thus the lifts of $S$
are orthonormal.

In their orthogonal complement of dimension $k=24-t$, $Q$ is ordinary
weight modulo four in a suitable basis. Here are details to fix the
sign. The sum of $\mathrm i^Q$ on the whole space is
$2\operatorname{Re}(1+\mathrm i)^{23}=2^{12}$. Removing $t$ orthogonal
unit vectors divides this by $(1+\mathrm i)^t$, leaving
$(1+\mathrm i)^k$. The complement cannot be alternating since the sum
would be real. Split off vectors of norm one. In dimension three a
remaining alternating plane with symplectic basis $u,v$ and orthogonal
unit $z$ gives the orthonormal basis $z+u,z+v,z+u+v$.
In an orthonormal basis a value three in place of one multiplies
the sum by $-\mathrm i$. As $k\le3$, none occurs.

A word outside $S$ is therefore specified uniquely by $T_x$ and a
label in $\F_2^k$ of weight $1-|T_x|$ modulo four. A singleton
support would duplicate a word of $S$. For $t=22$ there are at most
two empty supports and no supports of size two. Every triple has
label $11$. Delete at most $e$ words outside $S$ to remove all
distance-12 and distance-20 edges, always keeping $S$.
Two remaining triples cannot meet in one point. Their lifts would
have product one and form a triangle with that point. Hence their
binary supports are orthonormal and number at most 22. We conclude
\begin{equation}\label{large}
 D(S)\ge4\cdot127-8-22-e=478-e\qquad(t=22).
\end{equation}

\subsection{The case of 21 words}
Whenever \eqref{large} and \eqref{upper} exclude $t=22$, take
$S$ of size 21 in the graph remaining after the $r$ deletions.
An outside word with empty support would extend $S$ to an independent
set of size 22, even if the word had been deleted. Pairs
have label $111$ and triples have one of the three weight-two labels.
Write $M$ for the number of pair supports after the $r$ deletions.
Delete at most $H_0$ more words outside $S$ to remove the matching.
Write $M'$ and $P'$ for the remaining numbers of pairs and triples.

\begin{lemma}\label{support}
With this notation, $M\le20$ and $M'+P'\le54$. Consequently
$D(S)\ge438-e$.
\end{lemma}
\begin{proof}
Regard the $M$ pairs as edges of a simple graph on $S$.
Two pair words are contacts precisely when their supports are
disjoint. If the graph is a star, $M\le20$. Otherwise its maximum
degree is at most ten. Indeed for any point $i$ there is an edge
not using $i$. Its word and $i$ have all but at most two of the
edges through $i$ as common contact neighbours. At most two of
these neighbours use a matching contact, and there are at most
six common distance-16 neighbours.

If no three edges are disjoint, a maximum matching covers all edges
by at most four endpoints. This suffices at maximum degree at most
four. At a vertex of degree at least five the graph off that vertex
cannot contain two disjoint edges, since some incident edge avoids
both. It is a star or triangle with possible isolates, giving
$M\le10+10$. If instead there are three disjoint edges $a_1,a_2,a_3$,
their words form a triangle. Say the first two are matched. At most
four edges avoid both $a_1,a_2$, including $a_3$. Besides the three
chosen edges at most twelve join different chosen edges. Of those
meeting only $a_1$ or only $a_2$, apart from the chosen edges,
at most one occurs in total. Indeed its word must be matched to
the third word by the triangle with that word and the other of
the first two. Thus $M\le3+12+3+1$.

After the matching is removed the pair graph has no three disjoint
edges. A triple support is constant on every component of this graph.
Otherwise it would meet a pair once and form a contact triangle,
since $111$ is orthogonal to its label. It therefore avoids every
component of size at least four. Let $s$ count all vertices of
such components and put $k=21-s$.

Within each triple label the supports are orthonormal, as before.
Group them into components under intersection. Intersecting distinct
triples share two points, and this relation is transitive on distinct
triples, since two two-subsets of a triple meet. A component of at
least two triples either shares a fixed pair or is contained in four
points. Indeed from $abc,abd$ any triple missing the common pair
must be $acd$ or $bcd$, precluding a fifth point. A fixed pair
has at most six common distance-16 neighbours. Thus a component of
size $u\ge2$ uses at least $4+2[u-4]_+$ points, where
$[z]_+=\max(0,z)$, and $u\le6$. In particular five triples
need seven points and six need eight, since each case requires
a fixed pair.

If the other two labels have in total $n>16$ triples, at most
three components in the chosen label have size at least two.
Choose two triples in each such component. They already have two
common neighbours in $S$. Any triple of another label avoiding the
whole component is a further common neighbour because the labels
have product one. Thus at least $n-4$ triples meet each component,
whereas each triple meets at most three components. Four would
require $4(n-4)\le3n$.

If the other two labels together have at most 16 triples, then
$P'\le k+16$ by orthonormality in the chosen label. Otherwise, for each
label with $l\le3$ nonsingleton components and $j$ singletons,
put $a=k-4l-3j\ge0$. The number in that label is at most
\[
 4l+j+\min\{2l,2\lfloor a/4\rfloor+\one_{a\equiv3\bmod4}\}.
\]
Indeed a component with five triples uses three points beyond
the first four, and one with six uses four. Thus every two extra
triples cost at least four points and an unpaired extra costs three.
This gives the following bounds, also allowing $P'\le k+16$.
\[
\begin{array}{c|rrrrr}
 k\text{ at most}&21&17&15&14&11\\ \hline
 P'\text{ at most}&48&42&39&36&33
\end{array}
\]
For $s=0$, at most two nontrivial components give $M'\le6$.
For $s=4,5$, the large component has at most ten edges if alone,
and if there is another nontrivial component both have matching
number one, giving at most $s-1+3$ edges. For $6\le s\le9$ we have
$M'\le2s$. With two components use the same star argument.
With one, use the degree sum if the maximum degree is at most four,
and otherwise delete a maximum-degree vertex to leave a star or
triangle. Finally $M'\le20$ when $s\ge10$. The table now gives
$M'+P'\le54$ throughout.

Relative to four contacts per outside word, the first $r$ deletions
cost at most $2r$. The surviving pair and triple words cost
$2M'+P'$, and the matching deletions cost at most $H_0+M-M'$.
Thus $D(S)\ge4\cdot128-e-M-M'-P'\ge438-e$.
\end{proof}

\subsection{The integer test}
Given upper bounds for $F$ and $e$ we try each exact $e$ and every
$r=0,\ldots,\lfloor e/2\rfloor$. Use \eqref{edge2} with the aggregate
estimate, and either \eqref{edge1} or \eqref{edge2} with the pointwise
estimate. Round the lesser edge bound down. Round the lower bound of
Lemma~\ref{ind} up with $H=H_0$ and this edge bound. Require a result
at least 21, and always require \eqref{upper} to contradict
\eqref{large}. If only 21 is guaranteed, require \eqref{upper} also
to contradict Lemma~\ref{support}. Passing all these checks excludes
the budget. The maximum-degree exception already gives 22 words.
For example, take $e=30$, $F\le600$, $L=270$ and $r=10$.
Then \eqref{edge2} gives $E\le914$, so the lemma guarantees 21
words. The contact upper bounds for 21 and 22 words are 381 and
395, below the required 408 and 448. For $0\le e\le20$ the test
succeeds with
$F\le276+(32560-256e)/22$ and no pointwise estimate.
We henceforth take $e\ge21$.

\section{Counting marked triples}\label{profiles}
For a lower bound on $h$ let $R_0$ denote the resulting upper bound
on the right of \eqref{budget}. Discard $R_0<21\cdot256$.
We first treat $m>0$. Enumerate $a,b,c$ in their full ranges subject
to the parities of Section~\ref{costs}. Require $2b+c\ge w$ when
$w$ is even and $2a+c\ge m$ when $m$ is even, by the odd degrees.

Use each class in turn as a set of $n$ vertices with $s=23-n$
outside positions. On $A$ take the complement of the induced graph
of $q$, on $B$ the induced graph itself. Write $l$ for its size.
By \eqref{marks} internal marks count triples with an odd number of
edges. Marks with two vertices inside and one anchor outside count
nonedges after switching across the anchor's neighbourhood.

For $n\ge3$ switch across the neighbourhood of a vertex in the
fewest odd triples. This isolates it, preserves triangle parities
and leaves $i$ edges, one per odd triple through that vertex.
Thus the internal count is at least
\[
 g=\min_i\max\{\lceil ni/3\rceil,i(n-1-i)\},\qquad
 \min_{0\le j<n}|l-j(n-j)|\le i\le\binom{n-1}2 .
\]
The second term counts $i(n-2)$ edge incidences less at most
$2\binom i2$ for adjacent pairs. Set $g=0$ for smaller $n$.
For $s>0$ the anchor count is at least
\[
 f=\max\{0,s(\tbinom n2-l)-nc+\lceil c^2/s\rceil\}
\]
by summing cut sizes at cross degrees of sum $c$. Moreover an
internal triple and an anchor give either an odd triple or at least
one switched nonedge. Hence for $n\ge2$ add to $g+f$ the ceiling of
\[
 [s\tbinom n3-sg-(n-2)f]_+/\max(s,n-2).
\]
For $s=0$ use just $g$, and for $n<2$ use zero. Sum the two class
bounds.

For $m=1,22,23$ strengthen this sum by taking its maximum with
the following bound. On the larger class choose a switch leaving
the fewest edges $z$. Its parts have sizes $j,k=n-j$, with
$j\le k$ at even $n$ and $j$ even otherwise. Try all such $j$ and
$z=|l-jk|,|l-jk|+2,\ldots,l$. There are $t=(z+jk-l)/2$ switched
edges across the parts. The number $o$ of switched odd degrees is
\[
\begin{array}{c|cc}
 m& j\text{ even}&j\text{ odd}\\ \hline
 1&n-c&c\\
 22&c&n-c\\
 23&j&\text{--}
\end{array}
\]
by the degree rule and the possible single anchor. Require $2z\ge o$.
Use the internal lower bound
\[
 \max\left\{\lceil nz/3\rceil,z(n-1-z),
 z(n-2)-2\binom{2z-o+1}2,(z-t)\min(j,k)-(n-2)t\right\}.
\]
Indeed every vertex lies in at least $z$ odd triples by minimality.
For the third term concentrate excess degrees beyond the first on
one vertex, since at least $o$ degrees are positive. For the last,
omit the crossing edges, count triples with one internal edge and
a vertex opposite, then restore the omitted edges. Add the anchor
bound $\max(f,s(\binom n2-\lfloor n^2/4\rfloor-z))$ with zero if
$s=0$, since any two switches differ by a cut.

For each resulting profile try $21\le e\le(R_0-544)/256$, using
\[
 F\le276+8(w+a+b+c)+(R_0-256e)/22 .
\]
For $m\le2$ use the pointwise estimate with
$U+V\le\lfloor(R_0-256e)/352\rfloor$. The complete counts before
and after including the range of $e$ are
\[
\begin{array}{c|rrrrr}
m&1&2&21&22&23\\ \hline
\text{profiles}&100&28&4&3&127\\
\text{budgets}&133&61&0&5&233
\end{array}
\]
All other positive classes have zero profiles. The integer test
excludes every one of these budgets.

\section{The all-marked singleton class}\label{zero}

Here $m=0$, so $q$ has even degrees and an odd number $b$ of edges.
The remaining cost before pair and triple marks is 19680.
We describe the entire enumeration to specify the domain of the
last checks.

\subsection{Degree lists and budgets}
Generate descending lists of 23 even degrees with sum $2b$,
for odd $b$ with $176b+21\cdot256\le19680$. For a prefix of length
$j$ require its sum at most
$j(j-1)+\sum_{i>j}\min(j,d_i)$ by counting edges. While the tail
is unspecified, replace its contribution by the lesser of its
degree sum and $j(23-j)$. At each step try every even next degree
up to the preceding one for which the rest can fit.
Use the bounds
\[
 3h\ge\sum_i|b-d_i(23-d_i)|,\qquad
 h=23b-\sum_i d_i^2+4T ,
\]
where $T$ counts graph triangles. The first switches the neighbourhood
of each vertex to isolate it. The second counts edge incidences in
triples, subtracts twice the adjacent edge pairs, and corrects for
triangles. For each vertex $i$ sum $[d_i+d_j-23]_+$ over the $d_i$
smallest other degrees. The total is at most $6T$ by counting common
neighbours on oriented edges. For $b=3$ the graph is a triangle and
$h=61$. Use these lower bounds for $h$ in $R_0=19680-176b-48h$.

In this class the pair parity is
\begin{equation}\label{link}
 \sum_{k\ne i,j}g_{ijk}\equiv U+v_{ij}+V_i+V_j+(q^2)_{ij}\pmod2 .
\end{equation}
For fixed $i,j$ sum the all-minus triple cell over $k$. The sum
is even by row parity. At the representatives the cell is
$20-(l-(l\bmod2))/2$ where $l$ counts edges on the triple.
Its parity is the sum of the three pairwise products of these edge
indicators. The terms with $q_{ij}$ cancel by even degrees.
All seven displacements contribute to the cell modulo two,
giving \eqref{link}.

Write $r_0$ for the number of isolates and $r_2$ for the number of
degree-two vertices after the first two positions. A set of
\[
 P_0=\max(r_0,d_1+d_2-44+r_2)
\]
vertices can be taken to be either isolates or vertices adjacent
exactly to the first two. Indeed the latter two have at least
$d_1+d_2-2-21$ common neighbours in the tail before excluding
$21-r_2$ vertices. Call the selected vertices twins. A triple
containing two twins is unmarked, so its cost pays at least 96 per
unit for \emph{each} incident twin. For odd $U$ at least
$\binom{P_0}2-\lfloor P_0^2/4\rfloor-V$ twin pairs require odd
incidence in \eqref{link}, after allowing a cut and the displaced
pairs. A triple meeting three twins pays for all three pairs.

Try all nonnegative $U,V$ with $1120U+352V+21\cdot256\le R_0$.
Let $v_0$ be the number of distinct marked pairs with nonzero
displacement, from zero to $\min(b,V)$. Use
\[
 A_0=352v_0+1056(V-v_0)\le D_2 .
\]
This holds also for repeated units by the cost formula. For a lower
bound $B_0$ on $D_3$ take the maximum of zero, the twin-pair bound
above times 96 when applicable, and $96\lceil f/3\rceil$ where
$f=23-U-2V$ for even $V$, $2-U$ for $V=1$, and zero otherwise,
by \eqref{incidence-parity}. Try each $e\ge21$ with
\[
 J_0=R_0-1120U-A_0-256e\ge B_0,\qquad
 D_3+D_2-A_0\le J_0 .
\]
Use the graph test with
$F\le276+8(23+b)+(R_0-256e-B_0)/22$ and the pointwise estimate.
For $b>20$ allow the additional lower bound
\[
 L=256-4(44-d_1-d_2+b-d_1-d_2+1)-8(U+V).
\]
Indeed the graph of all pairs meeting either of the first two
positions differs from $q$ in at most $44-d_1-d_2+b-d_1-d_2+1$
edges, by counting omissions and additions. For that graph put
$y=x_1+x_2$. Before displacements the expression in \eqref{row}
is $300+(s-3)^2/2-4y(s-y)-4x_1x_2$, at least 256 by completing
the square for $y=0,\pm2$.

\subsection{Opposite slices}
Choose $n=[r_0-U]_+$ isolates with $u_i=0$. At each such $i$
and each word with $x_i=1$ sum only over the opposite slice.
Since $h_{ijk}=q_{jk}$, expansion of $W$ gives
\begin{align}
 2\sum_{y_i=-1} W(x\cdot y)&=57-L_i(x),&
 L_i(x)&=\sum_{j<k,\ j,k\ne i}(g_{ijk}-v_{jk})x_jx_k .\label{opposite}
\end{align}
Indeed $x_i y_i=-1$ cancels the linear terms on the other positions,
and there are 76 opposite words. On the 73 plus words
\begin{equation}\label{mean}
 \sum L_i=D_{3,i}/96-D_{2,\bar i}/352
\end{equation}
where the subscripts select triples through $i$ and pairs avoiding
$i$. Multiply each coefficient by
$(S_{jk}+S_{ijk})/2=1-4q_{jk}+4(v_{jk}+g_{ijk})$ to see this.

The coefficient graph of $L_i$, with multiplicity given by absolute
value, has constant degree parity $U+V_i$ by \eqref{link}.
Hence $L_i$ is constant modulo four on the plus slice, since changing
an even number of signs cuts an even number of edges. Its length
(the sum of absolute coefficients) is odd by \eqref{incidence-parity}.
For length below nine, let the baseline be the unique one of $3,-3$
in this residue class modulo four. If the sum of $W$ in \eqref{opposite}
is divisible by three, $L_i$ is odd and divisible by three, so equals
the baseline. Otherwise at least one exceptional pair crosses the slice
at this row. The deviation is at most eight, or four at length below five.

Try all counts $l,j,s$ of lengths at least nine, five through eight,
and below five, with sum $n$. As length is at most $G_i+V-V_i$,
require
\[
 H=96(l[9-V]_++j[5-V]_+)\le J_0 .
\]
The cost can be summed because a marked triple meets at most one
isolate. For $s>0$ require
$219\le4e+A_0/352+J_0/96$ by \eqref{mean}. Also require
\[
 (s+j/2)\left(219-\frac{A_0+J_0-H}{352}\right)
 \le48e+3J_0/96 .
\]
Indeed weight the middle group by one half. Each distance-12 pair
crosses twelve columns and affects at most one plus row per column.
A heavier pair crosses at most 22 columns, at most twelve times
its weight. Sum the deviations and use $\sum_i D_{3,i}=3D_3$.

\subsection{Five terms}
Suppose $U$ is even, $V\le5$ and $n>0$. Divide the cost of each
triple equally among its incident selected isolates if any. Choose
a vertex with least assigned cost and let $i_0$ be the floor of
this cost in units of 96. Try $0\le i_0\le J_0/(96n)$.
At this vertex $i$ we have
\[
 G_i\le i_0,\quad D_{3,i}/96\le3i_0+2,\quad
 D_2\le A_0+J_0-96ni_0 .
\]
If $i_0>2$ or $V+i_0>6$, retain the budget for the subsequent
tests. Otherwise the length is
at most five. With baseline $3$, the other values are $-1,-5$.
The latter needs at least two units of crossing weight on that
row, since the opposite sum is one modulo three whereas one
distance-12 edge contributes minus one. Thus require
$219-3i_0-2\le4e$ for this baseline.

With baseline $-3$, the value $1$ needs at least two units and
$5$ needs at least one. We claim the latter occurs at most
$B=\lfloor(70+6i_0)/4\rfloor$ times. At length five the coefficient
multigraph has even degrees, since 22 odd degrees would need
eleven edges. It contains a triangle or a five-cycle by decomposition
into cycles, allowing doubled edges. A value five aligns every term.
On a cycle edge the sum of $x_jx_k$ on the slice, taken with the
required sign, is at most $-1+6|g_{ijk}|$. Indeed there is no
cancellation of opposite units in a length-five sum with at most
six units available. For a pair correction alone the signed sum
is at most $-1$. A nonzero triple correction has magnitude one
and cannot be negative at a mark, since larger magnitudes or that
sign cost at least three assigned units by the cost formula.
Its signed sum is at most five, with a pair correction of opposite
sign only decreasing it.

On a triangle the indicator of alignment is one fourth of one
plus the three signed products when consistent, giving $B$. On
a five-cycle fix compatible signs on the five vertices. The square
of their signed sum is 25 at alignment. The five chords have
absolute slice sums at most three, since all available noncancelling
terms are on the cycle. Summing the square gives an upper bound
$(385+12i_0)/25\le(70+6i_0)/4$. Thus for this baseline require
\[
 219-(A_0+J_0-96ni_0)/352\le 2e+6B .
\]
The checker uses the weaker right side $\max(4e,2e+6B)$.

\subsection{Coincident links}
For a twin with $u_i=V_i=0$ call the array $(g_{ijk})_{j<k}$ its
link, zero on pairs containing $i$. There are at least
\[
 R=P_0-U-2(V-v_0)-v_0\one_{P_0>r_0}
\]
such twins, choosing isolates in a tie. For even $V$ require
$J_0\ge96R$ by \eqref{incidence-parity}. For odd $V$ the link masses are even.
If $J_0<192R$ one link is zero. Then all links in this group have
even degrees by \eqref{link}, since the common-neighbour counts
agree and the twin pairs have even common-neighbour count.
A nonzero link costs at least four assigned units. Indeed mass
two with even degrees needs a doubled edge, costing at least 960
if marked or 1344 before sharing if unmarked. There are therefore
at least $R-\lfloor J_0/384\rfloor$ zero links.

Suppose $U=0$ and at least 13 of these links vanish. For $i,j$
in this group, subtract the two signed sums to obtain
\begin{equation}\label{twin}
 \sum_y W(x\cdot y)(y_i-y_j)=(37-s)(x_i-x_j)/2,\qquad s=\sum_k x_k .
\end{equation}
In $8W$ the linear term contributes $(149-1)(x_i-x_j)$.
The quadratic contributes $-4s(x_i-x_j)$, using $S_k=-3$ and
the common triple representatives. Corrections agree because
neighbourhoods coincide and triples containing two twins are
unmarked.

When $s\not\equiv1\bmod3$ and $x$ is mixed on the group,
\eqref{twin} needs at least two incident weight units. Otherwise,
reducing modulo three, a single distance-12 neighbour must agree
with $x$ on the group or be its opposite. Indeed its signs must
be a nonconstant affine function of the two signs there. Neither
possibility permits distance 12. At most four rows are constant
on the group, since each fixed pattern leaves length at most ten.
Now $s\equiv3\bmod4$, so $(s-7)(s+5)$ is nonnegative for
$s\equiv1\bmod3$ and always at least $-32$. Summing gives
\[
 -32(e+4)\le\sum_x(s-7)(s+5)
 =-1144-8b+16\sum_{j<k}v_{jk}\le-1144-8b+16V .
\]

For $V=7$, even $U$ and $n>0$ there is a further test. If
$J_0<192(n-2(V-v_0))$, some selected isolate with $V_i=0$
has zero link. Equation \eqref{link} forces every $V_j$ even.
Thus at least $n-(V-v_0)-\lfloor J_0/384\rfloor$ selected isolates
have $V_i=0$ and zero link. If this is at least 13 then
$L=-\sum v_{jk}x_jx_k$ is common to all these columns. Its graph
has even degrees, so its residue modulo four is fixed on all rows.
It has length seven. Except on the at most four constant rows,
a deviation from the fixed baseline $3$ or $-3$ requires a crossing
exception at every plus position in the group. At most $e$ mixed
rows deviate. Indeed a deviating row of incident weight one has
a distance-12 neighbour constant on the group by \eqref{twin}
with the coefficient modified by $\sum u_kx_k$ when $U\ne0$.
The same expansion works since $u_i=u_j=0$. A mixed neighbour
would again have to agree or be opposite. Charge this whole edge
to the mixed row. Every other deviating mixed row can charge half
of its incident weight. No edge is overcharged. Consequently
\[
 447-4V-(A_0+3J_0)/352\le8(e+4).
\]
Here $-\sum_x L=D_2/352+4\sum v_{jk}^2$ and
$704\sum(v_{jk}^2-|v_{jk}|)\le D_2-A_0$ by the displacement
formula, allowing just one cheap unit per displaced marked pair.

\subsection{The final cancellations}
For $V=6$ and even $U$ require $J_0\ge96n$. At a selected isolate
with even $V_i$ the link mass is odd. For odd $V_i$ the coefficient
degrees are all odd, requiring $G_i+6-V_i\ge11$, hence $G_i\ge6$.
The enumeration gives 134 degree lists and 12,834 budgets. Of these
880 remain after the contact test, and 244 after the three length
ranges. After the further tests the only triples $(b,e,J_0)$ are
\[
 (3,39,2016),\qquad (3,38,2272),\qquad (5,37,1952).
\]
In each case $U=0,V=6,v_0=b$ and
$96n\le J_0<96(n+5)$ with $J_0-96n<704$. Hence all isolates
have even $V_i$. All marked pairs have displacement $+1$ and all
other displaced pairs have displacement $-1$, with no repetitions,
since a departure costs at least 704 extra.

There is an isolate with a single positive link edge on a marked
pair. Indeed every isolate costs at least one assigned unit. A
mass-one link has endpoints of odd $V_j$ by \eqref{link}, so neither
is an isolate. It cannot share its cost. Unless it is positive on
a mark it costs at least three units, as does a link of larger odd
mass. There are at least 18 isolates in these lists, so the extra
budget cannot pay for this at every isolate. At the chosen isolate
the link edge cancels the pair displacement. The remaining length
is at most five. In the alignment argument every surviving term
is now a pair correction alone, giving $B=17$ (the cancelled edge
has slice sum five and could be a chord of a five-cycle, adding
at most four to the numerator 385, still sufficient).
But $218>4e$ and
\[
 219-(A_0+J_0-96n)/352>\max(4e,2e+102)
\]
in all three cases. This excludes both baselines and proves
Theorem~\ref{main}. \qed

\appendix
\section{A direct exclusion of 150 words}\label{hand}

The gain from the graph and slice calculations can be seen by
changing the parity of the proposed size. With one more word,
\eqref{cubic} leaves so few exceptional pairs that we can argue
on the rows incident to none of them.

\begin{proposition}\label{direct}
There is no binary code of length 23, minimum distance at least
ten and size 150. Thus $A(22,9)=A(23,10)\le149$.
\end{proposition}

Again puncture and extend, now with $|C|=150$. We retain $S_I$,
$P$, $W$ and the cell counts of Section~\ref{costs}. The other
notation in this appendix is local. Call a column even or odd
according to the number of minus signs. Negating a column preserves
this parity and all distances. The rows retain a common binary
weight parity, which may change. The all-plus cell in \eqref{cells}
gives
\begin{equation}\label{cell}
 S_{ijk}\equiv-150-S_i-S_j-S_k-S_{ij}-S_{ik}-S_{jk}\pmod8 .
\end{equation}

\subsection{The cost of exceptional pairs}
Call an unordered pair of different rows \emph{exceptional} if
its distance lies outside $\{10,14,16\}$. In this appendix let
$e$ count these pairs, each once. A row is \emph{regular} if it
belongs to none. At most $2e$ rows are irregular. Each exceptional
pair has weight $-P/128\ge1$, so \eqref{cubic} implies
\begin{equation}\label{budget150}
 70\sum_i S_i^2+22\sum_{i<j} S_{ij}^2+6\sum_{i<j<k} S_{ijk}^2
       +256e\le150(17920-118\cdot150)=33000 .
\end{equation}

Let $m$ columns be even and $n=23-m$ odd. Then $n$ is even by
summing all binary row weights. If $I$ contains $k$ odd columns
then $S_I\equiv150-2k\bmod4$, since the parity of the number of
negative products is that of $k$. For even $k$ we must pay for
a square of at least four. Subtracting these minima leaves
\begin{equation}\label{remaining}
 R=33000-4\left[70m+22\left(\binom m2+\binom n2\right)
              +6\left(\binom m3+m\binom n2\right)\right].
\end{equation}
At $m=1,3$ this gives $6848,1472$, respectively. For odd $m$
from 5 through 23 the largest value is $-1344$. Thus $e\le26$
or $e\le5$ in the two possible cases. Below, costs refer to excesses
over the minima. In particular
$(\pm2+8v)^2-4\ge32v^2$ for integral $v$.

\subsection{Switching to a sparse graph}
On the odd columns write $S_i=4d_i$ and introduce a graph with
edge indicators $b_{ij}$ given by $S_{ij}\equiv-2+4b_{ij}\bmod8$.
By \eqref{cell} an all-odd triple has $S_{ijk}\equiv4\bmod8$
precisely when
\[
           d_i+d_j+d_k+b_{ij}+b_{ik}+b_{jk}\equiv1\pmod2 .
\]
Call such triples marked, and let $h$ count them. If $w$ of the
$d_i$ are odd, then
\[
          1120w+96h\le R,\qquad
          (n-3)h\ge w\binom{n-w}{3}.
\]
Indeed on any four vertices each edge occurs twice and each vertex
three times in the parity test. A four-set containing exactly one
odd $d_i$ therefore contains a marked triple. At $n=22$ the possibilities
$1\le w\le6$ would force at least 1330 such four-sets, so $h\ge70$.
At $n=20$ only $w=1$ needs consideration and would give $h\ge57$.
Both exceed the available cost together with $1120w$.
Thus $S_i=8l_i$ on the odd columns.

Negating an odd column toggles its incident edges and preserves
the marked triples. Take a vertex in at most $\lfloor3h/n\rfloor$
marked triples and negate each of its neighbours. It is now isolated.
The remaining edges correspond precisely to the marked triples
through it. Writing $b$ for the number of edges gives
\[
          b\le\lfloor3h/n\rfloor,\qquad
          h\ge b(n-2)-2\binom b2=b(n-1-b).
\]
In the incidence count a triple with two or three edges loses two,
and each such triple contains an adjacent pair of edges. For $n=20$,
$h\le15$ gives $b\le2$ and then $b=0$. For $n=22$, $h\le71$
gives $b\le9$ and then $b\le4$. Independently negate even columns
as necessary so that $S_a\equiv2\bmod8$ on each.

\subsection{Two counts of neighbours}
At a regular row $x$ let $f,c$ count the neighbours at 14 and 16.
Put $L=\sum_i S_i x_i$ and $z_k=\sum_{v:d(x,v)=16}x_kv_k$.
The sum of $X$ over $v$ gives the first identity below. For the
second, sum $8W(X)=(X-3)(X+5)/2=4+K_1+K_2$, which takes the values
$280,0,0,24$ at distances $0,10,14,16$.
\begin{equation}\label{localc}
 L=470-8f-12c,\qquad
 24c=320+L+\sum_{i<j} S_{ij}x_i x_j .
\end{equation}
Multiplying the same quadratic by $x_kv_k$ before summing gives
\begin{equation}\label{localz}
 24z_k=-130+L+3S_k x_k+
 x_k\left(\sum_{i\ne k}S_{ik}x_i+
             \sum_{\substack{i<j\\i,j\ne k}}S_{ijk}x_i x_j\right).
\end{equation}
Indeed the $k$ term of $K_1$ contributes 150, the diagonal costs
280 and terms of $K_2$ containing $k$ contribute $L-S_k x_k$.
The decisive extra constraint is $z_k\equiv c\bmod2$ for every $k$.
We first use \eqref{localz} to force identical signs and then,
in the last case, to force a rank bound.

\subsection{Three even columns}

Here $R=1472$. All single sums $S_i$ on odd columns vanish and those on even columns
equal 2, since the least deviations cost 4480 and 2240. Write
$y_i$ for the odd-column signs, $A$ for the sum of the three even
signs and $S_{ai}=4q_{ai}$ for mixed pairs with $a$ even. Among
odd columns $S_{ij}=-2+8B_{ij}$ and $S_{ijk}\equiv0\bmod8$.
By \eqref{cell}, $S_{aij}\equiv2(-1)^{q_{ai}+q_{aj}}\bmod8$.

\begin{samepage}
Discard all odd indices touched by the deviations in this table.
\begin{center}
\begin{tabular}{lrr}
\toprule
Deviation & Minimum cost & Indices per occurrence\\
\midrule
$q_{ai}\ne0$ &352&1\\
$B_{ij}\ne0$ &704&2\\
Nonzero all-odd triple sum &384&3\\
Nonzero triple sum with two even columns &96&1\\
$S_{aij}\ne2(-1)^{q_{ai}+q_{aj}}$ &192&2\\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}
Each discarded index costs at least 96 on average. At least
$20-\lfloor1472/96\rfloor=5$ remain. For any remaining $k$ and
regular row with $A=1$, equation \eqref{localz} becomes
\[
 24z_k=-128+y_k H,\qquad
 H=\sum_{i\ {\rm odd}}\left(-2+2\sum_{a\ {\rm even}}
                   x_a(-1)^{q_{ai}}\right)y_i .
\]
The term $i=k$ may be included since $q_{ak}=0$ and $A=1$.
Thus $H$ is common to the remaining indices. Both signs cannot
occur, since $24$ does not divide $256$. These columns agree on
every such row.

For each of the three even-column patterns with $A=1$ there are
at least 14 rows. Indeed $|S_{ab}|\le6$ and $|S_{abc}|\le15$
for the even columns by the costs in \eqref{budget150}, and the cell
formula gives at least $(150-6-3\cdot6-15)/8>13$.
At least $42-10=32$ such rows are regular. Yet fixing five agreeing
columns gives only two cells. In a cell of size $N>0$, deleting
the five fixed positions gives $10\binom N2\le18N^2/4$, since
each position separates at most $N^2/4$ pairs. Thus $N\le10$,
a contradiction.

\subsection{One even column}\label{one}

Index the even column by 0. Denote its sign by $a$, the 22 others
by $y_i$, and set $t=\sum_i y_i$. Indices $i,j,k$ now range over
these 22 positions. Use the integers
\[
 S_0=2+8p,\quad S_i=8l_i,\quad S_{0i}=4q_i,\quad
 S_{ij}=-2+4b_{ij}+8B_{ij}.
\]
In particular $p\in\{-1,0,1\}$, and $\sum l_i^2\le1$ since each
nonzero $l_i$ costs at least 4480 of $R=6848$.
The mixed pairs cost $352\sum q_i^2$. By \eqref{cell},
\begin{equation}\label{mixed}
        S_{0ij}=2(-1)^{b_{ij}+q_i+q_j}+8G_{ij}.
\end{equation}
All arrays are symmetric in their odd indices. Their $\ell^1$
norms count each unordered index set once.

\subsubsection{Determining row parity}
Let $\rho$ denote the common binary row parity after switching.
Take the binary inner product of odd column $i$ with the sum of
all columns, obtaining $\rho$ modulo two. The diagonal contributes
one. The intersection with another odd column $j$ has parity
$1+b_{ij}$ by the count $(150-S_i-S_j+S_{ij})/4$, and the
intersection with column 0 has parity $1+q_i$. Hence
\begin{equation}\label{q}
             q_i\equiv 1+\rho+\deg_b(i)\pmod2 .
\end{equation}
For $\rho=0$ at least $22-2b$ of the $q_i$ would be odd, but
$352(22-2b)+96b(21-b)>6848$ for $0\le b\le4$.
Thus $\rho=1$. The odd $q_i$ occur precisely at odd-degree vertices,
so their number is even.

Call $a=1$ the plus slice and $a=-1$ the minus slice. Row parity
gives $t\equiv0\bmod4$ on the plus slice and $t\equiv2\bmod4$
on the minus slice. For regular rows \eqref{localc} gives $c$ odd
on the plus slice and even on the minus slice, since $L\equiv2a\bmod8$.
Set $D=pa+\sum_i l_i y_i$. Substituting
$-2\sum_{i<j}y_i y_j=22-t^2$ in \eqref{localc} gives
\begin{equation}\label{basic}
 24c=342+2a-t^2+8D+
       4\left(a\sum_i q_i y_i+\sum_{i<j}(b_{ij}+2B_{ij})y_i y_j\right).
\end{equation}
There are at most 52 irregular rows. On any regular row the first
three terms sum to zero modulo eight, so $b$ is even.
If $b=4$, then $h\ge68$ leaves only 320, forcing all $q_i=0$.
A four-edge simple graph with all degrees even must be a four-cycle.
It has $4\cdot20-2\cdot4=72$ marked triples, exceeding 71.
This leaves $b=0,2$.

We will use one obstruction twice. On a regular plus row, if
$24c=344-t^2+4H$, then $H$ is a nonzero multiple of four.
Reduction modulo 16 gives divisibility by four. If $H=0$, then
$t^2\equiv32\bmod48$, whereas a multiple of four has square
0 or 16 modulo 48.

\subsubsection{No edges}
Here $q_i=2Q_i$ and $S_{ijk}=8U_{ijk}$.
Write $C_p=70((2+8p)^2-4)$. From \eqref{budget150} we obtain
\begin{equation}\label{zero150}
\begin{split}
 C_p+4480\sum l_i^2+1408\norm Q_1+704\norm B_1
             +192\norm G_1+384\norm U_1+256e\le6848 .
\end{split}
\end{equation}
For example a displacement by $8B_{ij}$ costs at least
$704B_{ij}^2\ge704|B_{ij}|$. Each slice contains regular rows
since the plus slice has $76+4p$ rows. On a regular plus row
\[
            F=D+\sum_i Q_i y_i+\sum_{i<j}B_{ij}y_i y_j
\]
is even and nonzero by applying the obstruction to $H=2F$.

To keep the coordinate signs in \eqref{localz}, put
\[
 T_k=y_k\left(aQ_k+\sum_{i\ne k}(B_{ik}+aG_{ik})y_i+
             \sum_{\substack{i<j\\i,j\ne k}}U_{ijk}y_i y_j\right).
\]
Let $m_k$ be the sum of the absolute values of its coefficients,
counting $B,G$ separately. Then $|T_k|\le m_k$ and
$T_k\equiv m_k\bmod2$. In \eqref{localz} the constant parts of
the pair and mixed triple sums contribute $2(a-1)y_k(t-y_k)$.
Collecting terms and dividing by four yields
\begin{equation}\label{T}
  6z_k=-32-\frac{1-a}{2}y_k t+2(D+3l_k y_k+T_k).
\end{equation}
For regular plus rows $z_k$ is odd, so
\begin{equation}\label{Tplus}
                T_k\equiv1-D-3l_k y_k\pmod6 .
\end{equation}
The four array terms in \eqref{zero150} can be regrouped as
\begin{equation}\label{mass}
         96\sum_k m_k+1312\norm Q_1+512\norm B_1+96\norm U_1
\end{equation}
because the terms involve one, two, two and three odd indices,
respectively. This lets us convert many local congruences into a
single cost.

First $p=1$ costs 6720, leaving only 128 and forcing $F=1$, impossible.
If $l_i=\pm1$, choose a regular plus row with $l_i y_i=-1$.
Indeed $p=0$ or $-1$, $|S_{0i}|\le8$ by the remaining cost, and
that cell contains at least $(150-6-8-8)/4=32$ rows, whereas
$2e\le18$. Then $D=p-1$, so \eqref{Tplus} forces $m_k\ge2$ at
all 21 other indices. This costs at least $4480+42\cdot96>6848$.
Finally if $p=-1$ and all $l_i=0$, then $m_k\ge2$ everywhere.
Evenness of $F$ requires a nonzero $Q$ or $B$. The cost is at least
$2240+44\cdot96+512>6848$.

Thus $p=0$ and all $l_i=0$. By \eqref{Tplus} each $m_k$ is odd.
Since $F$ is even and nonzero, $\norm Q_1+\norm B_1\ge2$, and
\eqref{mass} gives
\[
              96\sum_k m_k+1024+256e\le6848 .
\]
Hence $e\le14$, and at least two indices have $m_k=1$, since
$1+21\cdot3=64$ would exceed the allowed sum.

For any such index $T_k=1$ on every regular plus row, of which
there are at least $76-28=48$. Its only term cannot be from
$Q,B,G$. Indeed such a term would be a signed single or pair on
this slice, and
\[
       \sum_{a=1}y_k=4Q_k,\qquad
       \sum_{a=1}y_i y_k=4(B_{ik}+G_{ik}),
\]
where the sums range over the full plus slice. The single term would
sum to at most four, giving at most 40 positive signs. Thus
$T_k=U_{ijk}y_i y_j y_k$ with $|U_{ijk}|=1$. Its sum over all rows
is $8U_{ijk}^2=8$, so it is positive on exactly 79 rows.

Take two such indices $k,k'$. On the minus slice the sum of
$y_k y_{k'}$ is $(-2-2)/2=-2$ by \eqref{mixed}, since neither
index meets a nonzero $B$ or $G$. They disagree on 38 of the
74 rows. On regular minus rows \eqref{T} and evenness of $z_k$
give $T_k\equiv-2+y_k t/2\bmod6$. At a disagreement the two
$T$ values therefore sum to $2\bmod6$, forcing both to be one.
The plus rows and minus disagreements together give at least
$76+38-2e\ge86$ positive values, contradicting 79.

\subsubsection{Two edges}
Let $J$ be the set of endpoints and $O$ the odd-degree vertices.
Each edge belongs to 20 triples. A triple containing both edges
is unmarked, giving the following residual cost $R_*$ after
subtracting $96h+352|O|$.
\[
\begin{array}{lrrrr}
\toprule
 & |J| & |O| & h & R_*\\ \midrule
 \text{Adjacent}&3&2&38&2496\\
 \text{Disjoint}&4&4&40&1600\\
\bottomrule
\end{array}
\]
It follows that $l_i=0$, $p=0$ or $-1$ and $|q_i|=1$ on $O$.
Indeed magnitude three would cost an additional $352(9-1)=2816$.
Off $O$ put $q_i=2Q_i$ and on $O$ put $Q_i=0$. Set
$s=\norm B_1+\norm Q_1$, costing at least $704s$.

For adjacent edges and $p=0$ we must have $s\ge1$. Otherwise
label the edges $ij,ik$. On a regular plus row \eqref{basic}
reduces to $24c=344-t^2+4H$ with
\[
             H=(q_j+y_i)y_j+(q_k+y_i)y_k .
\]
As $H$ is a nonzero multiple of four, both terms are nonzero.
Thus $y_i=q_j=q_k$ on at least $76-2\lfloor2496/256\rfloor=58$
plus rows. But $S_i=S_{0i}=0$ gives only 38 of either sign there.

Let $g=\norm G_1$ and let $u$ count all-odd triples whose absolute
sum exceeds the minimum in its residue class modulo eight, namely
4 if marked and zero otherwise. Each costs at least 384 extra. Thus
\begin{equation}\label{residual}
             704s+2240|p|+192g+384u+256e\le R_* .
\end{equation}

We show that the odd columns are independent as real vectors on the
full plus slice. Their Gram matrix has diagonal $N=76+4p$ and entries
off the diagonal
\begin{equation}\label{gram}
 \frac{S_{ij}+S_{0ij}}2
    =-1+2b_{ij}+(-1)^{b_{ij}+q_i+q_j}+4(B_{ij}+G_{ij}).
\end{equation}
Before the last term the expression vanishes except across the cut
$O,O^c$, where its magnitude is two. Thus this part of the
off-diagonal matrix has Frobenius norm at most
$2\sqrt{2\cdot4\cdot18}=24$. The other part has squared Frobenius
norm bounded by
\[
 32\sum_{i<j}(B_{ij}+G_{ij})^2
 \le 32\left(\frac1{704}+\frac1{192}\right)
              \sum_{i<j}(704B_{ij}^2+192G_{ij}^2)<24^2 .
\]
Here the sum of costs is at most 2496 by the original squared
displacement estimate, before replacing squares by absolute values.
The off-diagonal operator norm is less than $48<N$, proving
positive definiteness.

Choose a set $K$ of odd indices by the following deletions.
Remove $J$, the support of $Q$, the endpoints of nonzero $B$ and
the vertices of the $u$ triples. Also, in the full multigraph with
edge multiplicities $|G_{ij}|$, remove every vertex of degree at
least two and one endpoint of each isolated edge. The latter rule
removes at most $g$ vertices, by the degree sum in each component.
It leaves no internal $G$-edge in $K$, and each member has total
$G$-degree at most one. By \eqref{residual},
\begin{align}
 |K|-2e&\ge22-|J|-2s-g-3u-2e \nonumber\\
 &\ge22-|J|-R_*/128+(704/128-2)s+(2240/128)|p|>2 . \label{rank}
\end{align}
Indeed for adjacent edges either $s\ge1$ or $p=-1$, giving at least
3. For disjoint edges the lower bound is $5.5$.

For $k\in K$, the only marked triples containing $k$ come from the
two edges, and their sums are $4\epsilon_{ijk}$ with
$\epsilon_{ijk}=\pm1$. Also $S_{ik}+S_{0ik}=-4\,\one_{i\in O}+8G_{ik}$
for $i\ne k$ by \eqref{gram}. Thus on regular plus rows
\eqref{localz} gives
\[
 6z_k=-32+2p+y_k H_k,\qquad
 H_k=-\sum_{i\in O}y_i+2\sum_{i\ne k}G_{ik}y_i+
                         \sum_{ij\ {\rm edge}}\epsilon_{ijk}y_i y_j .
\]
Since $z_k$ is odd, $y_k H_k\equiv2-2p\bmod12$.
For $p=0$ we have $|H_k|\le4+2+2=8$, forcing $y_k H_k=2$.
For $p=-1$ only adjacent edges are affordable and $|H_k|\le6$,
forcing $y_k H_k=4$. Consequently the linear forms
\[
               (2-2p)y_k+\sum_{i\in O}y_i-2\sum_{i\ne k}G_{ik}y_i,
                          \qquad k\in K ,
\]
on the regular plus rows lie in the span of the two products $y_i y_j$
corresponding to the edges. But the coefficient matrix on $K$ is
$(2-2p)I$. By independence on the full plus slice these forms have
rank $|K|$ there. Removing at most $2e$ irregular rows leaves rank
greater than two by \eqref{rank}. This contradiction completes the
proof of Proposition~\ref{direct}. \qed

\section*{Computational material}
The incidence search checks the fifteen graphs in Lemma~\ref{local}.
A rational calculation tests the triangle allocations and
\eqref{finaltest} over the full row and energy ranges. For length 23
the accompanying integer program supplies the table for
Lemma~\ref{ind}, verifies its inequalities and generates the degree
lists and budgets of Sections~\ref{profiles} and~\ref{zero}.
It clears denominators and uses integer square roots. An optional
linear program searches for potentials. Only the verified rational
inequalities enter the proof. The supplement also checks the
arithmetic of Appendix~\ref{hand}.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.


\begin{thebibliography}{9}\raggedright
\bibitem{Best76} M. R. Best, A. E. Brouwer, F. J. MacWilliams,
A. M. Odlyzko and N. J. A. Sloane,
\emph{Bounds for binary codes of length less than 25},
\href{https://ir.cwi.nl/pub/6624/6624D.pdf}{Mathematisch Centrum report
ZN 66/76}, Amsterdam (1976).
\bibitem{Best} M. R. Best, A. E. Brouwer, F. J. MacWilliams,
A. M. Odlyzko and N. J. A. Sloane,
\href{https://neilsloane.com/doc/Me54.pdf}{\emph{Bounds for binary
codes of length less than 25}}, IEEE Trans. Inform. Theory
\textbf{24} (1978), 81--93.
\bibitem{Brouwer} A. E. Brouwer,
\href{https://aeb.win.tue.nl/codes/binary-1.html}{\emph{Small binary codes.
Table of general binary codes}}, accessed 1 January 2027.
\bibitem{CZL} Z. Chen, L. Zhu and F. Long,
\emph{A cutting-plane method for exact-size code bounds, with fifteen
new upper bounds for binary codes}, \href{https://doi.org/10.5281/zenodo.23599648}{Zenodo 23599648} (2026).
\bibitem{GMS} D. C. Gijswijt, H. D. Mittelmann and A. Schrijver,
\emph{Semidefinite code bounds based on quadruple distances},
\href{https://arxiv.org/abs/1005.4959v1}{arXiv:1005.4959v1} (2010).
\bibitem{Luo} Y. Luo, Z. Liu, Y. Yuan, Z. Yang and A. C.-C. Yao,
\emph{TCSExam: Evaluating frontier LLMs on the full range of TCS research},
\href{https://arxiv.org/abs/2611.07962v1}{arXiv:2611.07962v1} (2026).
\bibitem{Shoal} The Shoal team,
\href{https://shoal.club/news/binary-code-a22-10/}{\emph{$A(22,10)\le82$:
a binary code of length 22 and distance 10 has at most 82 words}},
v1, 17 November 2026.
\bibitem{Shearer} J. B. Shearer,
\href{https://research.ibm.com/publications/a-note-on-the-independence-number-of-triangle-free-graphs-ii}{\emph{A note on the independence number of triangle-free graphs, II}},
J. Combin. Theory Ser. B \textbf{53} (1991).
\bibitem{TY} P.-C. Tseng and W.-H. Yu,
\emph{Integer projections and capacity: new upper bounds for binary codes},
\href{https://arxiv.org/abs/2612.18146v2}{arXiv:2612.18146v2} (2026).
\end{thebibliography}
\end{document}